\documentclass[10pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb,microtype}
\usepackage[hidelinks,pdfencoding=auto]{hyperref}
\hypersetup{
  pdftitle={Random flag complexes, integral homology, and bouquets of spheres},
  pdfauthor={Yutong Zhang and Yaoran Yang},
  pdfkeywords={random topology, flag complexes, integral homology, torsion, connectivity}}
\newtheorem{mainthm}{Theorem}

\newtheorem{lemma}{Lemma}
\newtheorem{corollary}{Corollary}
\newtheorem{proposition}{Proposition}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}
\newcommand{\HH}{\widetilde H}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\cF}{\mathcal F}
\newcommand{\cL}{\mathcal L}
\newcommand{\cA}{\mathcal A}
\newcommand{\cG}{\mathcal G}
\newcommand{\ind}{\mathbf 1}
\DeclareMathOperator{\rk}{rank}
\DeclareMathOperator{\lk}{lk}
\DeclareMathOperator{\Tor}{Tor}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\im}{im}
\newcommand{\whp}{w.h.p.}
\newcommand{\eps}{\varepsilon}

\title[Random flag complexes and bouquets of spheres]
  {Random flag complexes, integral homology, and bouquets of spheres}
\author{Yutong Zhang}
\author{Yaoran Yang}
\address{School of Mathematics, Sichuan University, Chengdu 610064, China}
\subjclass[2020]{Primary 60C05. Secondary 05C80, 05E45, 55U10, 55P15}
\keywords{Random flag complex, integral homology, torsion, homotopy
  connectivity, bouquet of spheres, random graph process}

\begin{document}
\begin{abstract}
Let $X(n,p)$ be the clique complex of the Erd\H{o}s--R\'enyi random graph
$G(n,p)$. For every fixed integer $k\ge 3$ there is a constant $D_k>0$ such that
if $np^k\ge D_k\log n$ and $p=o(n^{-1/(k+1)})$, then $X(n,p)$ is
homotopy equivalent to a bouquet of $k$-spheres with high probability.
This proves Kahle's bouquet-of-spheres conjecture. For each fixed integer $r\ge 0$
we bound the probability that $\widetilde H_r(X(n,p);\mathbb Z)$ is
nonzero by $A_r n^{B_r}\exp(-c_rnp^{r+1})$. The bound extends to an
inhomogeneous multiparameter model. We partially expose the vertex links
to choose generating cycles. Revealing the remaining trials one vertex
at a time gives cone fillings for a random subfamily. We use these
fillings first to reduce the rank and then to reduce the logarithm of
the order of the remaining finite homology group.
\end{abstract}
\maketitle

\section*{Introduction}
The random flag complex $X(n,p)$ has vertex set $[n]=\{1,\ldots,n\}$
and a face for each clique of $G(n,p)$, where edges appear independently
with probability $p=p(n)$. We say that an event holds with high
probability (\whp) if its probability tends to one as $n\to\infty$.

Kahle \cite[Corollary~1.3, part~(2)]{K14} proved that for fixed $k\ge3$
and $\eps>0$, if $n^{-1/k+\eps}\le p\le n^{-1/(k+1)-\eps}$, then
$X(n,p)$ has the rational homotopy type of a bouquet of $k$-spheres
\whp{} He conjectured that $X(n,p)$ is homotopy equivalent to such a bouquet in this range \cite[Conjecture~5.2, p.~1104]{K14}.

\begin{mainthm}\label{thm:bouquet}
For each fixed integer $k\ge3$ there is a constant $D_k>0$ with the
following property. Fix $\eps>0$. If
\[
       (D_k\log n/n)^{1/k}\le p\le n^{-1/(k+1)-\eps},
\]
then, with $b=\rk H_k(X(n,p);\Z)$, we have
\[
       X(n,p)\simeq\bigvee_{\ell=1}^{b}S^k
       \quad\text{with high probability}.
\]
Moreover,
\[
       \frac{b}{\binom n{k+1}p^{\binom{k+1}2}}
           \xrightarrow{\;\PP\;}1 .
\]
\end{mainthm}

Since $n^{k\eps}/\log n\to\infty$, Theorem~\ref{thm:bouquet} covers
the full conjectured range. See also \cite[Conjecture~22.3.9]{Survey}.
Newman's collapsibility result allows us to replace the upper bound by
$p=o(n^{-1/(k+1)})$ in both conclusions
(Section~\ref{sec:bouquet}).

As Kahle observed in \cite[\S9]{K09}, a proof must account for
torsion in integral homology. For example, a $\Z/2\Z$ summand
disappears on tensoring with $\Q$, and the primes occurring in the
torsion subgroup may vary with the complex.

For $k=3$, Mehta \cite[Theorem~1.2 and Corollary~1.3]{Mehta} proved
vanishing of $H_2(X(n,p);\Z)$ for $p\ge n^{-2/7+\eps}$ and the bouquet
conclusion for $n^{-2/7+\eps}\le p\le n^{-1/4-\eps}$, both \whp{}
His proof uses a vertex filtration to bound the order of a homology
group and then tracks homology along the random graph process. We use
a vertex filtration for both steps. When a new vertex is added, every
cycle in its link bounds a cone. We choose generators of the old
homology using a partial exposure of the link. The remaining trials
give each generator a uniform lower bound on its chance of bounding
such a cone. We apply the same estimate to the rank and, once it
vanishes, to the logarithm of the order of the remaining group.

\section{A bound for integral homology}\label{sec:model}
We work in the lower model of random simplicial complexes, allowing
the parameters to depend on the individual faces. Keep all $n\ge1$
vertices. For every $S\subseteq[n]$ with $|S|\ge2$, take independent
Bernoulli variables $\xi_S$ with $\PP(\xi_S=1)=a_S$. Put
\[
 S\in X\quad\Longleftrightarrow\quad
 \xi_T=1\text{ for every }T\subseteq S\text{ with }|T|\ge2 .
\]
Write $X[U]$ for the subcomplex induced by a vertex set $U$.
Only the $(r+1)$-skeleton enters the computation of $H_r(X;\Z)$.
With $a_S=p_i$ for $|S|=i+1$, this is the multiparameter model of
Costa and Farber \cite{CF} with all vertices retained. We assume only
that $a_S\ge p_i$ for $|S|=i+1$, where $0\le p_i\le1$. This class of
distributions is closed under forcing any specified trials to succeed.

For $r\ge0$ let
\[
  \rho_r=\prod_{i=1}^{r+1}p_i^{\binom{r+1}i},
  \qquad \lambda_r=n\rho_r .
\]
For an $(r+1)$-set $\sigma$ with $\PP(\sigma\in X)>0$ and a fixed
vertex $v\notin\sigma$, we have
$\PP(\sigma\cup\{v\}\in X\mid\sigma\in X)\ge\rho_r$.
The additional trials are indexed by $\{v\}\cup S$ for
$\varnothing\ne S\subseteq\sigma$.

\begin{mainthm}\label{thm:vanish}
For every fixed integer $r\ge0$ there are positive constants
$A_r,B_r,c_r$, depending only on $r$, such that
\begin{equation}\label{eq:vanish}
 \PP\{\HH_r(X;\Z)\ne0\}\le A_r n^{B_r}\exp(-c_r\lambda_r).
\end{equation}
\end{mainthm}

For the flag complex, $p_1=p$ and $p_i=1$ for $i\ge2$, so
$\lambda_r=np^{r+1}$. In degree two the general parameter is
$np_1^3p_2^3p_3$. Extending a triangle to a tetrahedron requires
three edges, three further triangles and the tetrahedron itself.
With a complete $2$-skeleton the parameter reduces to $np_3$.

In the proof we fix $r$ and put $\lambda=\lambda_r$. We use $C_1,C_2,c$
for positive constants depending only on $r$, which may change from
line to line. A union bound over $O_r(n^s)$ events with probabilities
at most $C_1n^{C_2}e^{-c\lambda}$ gives a bound of the same form
whenever $s$ depends only on $r$. All
logarithms are natural.

\section{Generating cycles with prescribed supports}\label{sec:cycles}
Let $K$ be a finite simplicial complex and $r\ge1$. We use its
augmented simplicial chain complex over $\Z$, with
$C_{-1}(K)=\Z$ and $\partial v=1$ for each vertex $v$. Fix an
orientation of each nonempty face.

\begin{lemma}\label{lem:cycles}
For each face $\tau$ of $K$ of dimension at most $r$, including the
empty face, let $Y_\tau\subseteq K$ be a subcomplex containing $\tau$.
Suppose $Y_\eta\subseteq Y_\tau$ whenever $\eta\subseteq\tau$, that
$Y_\varnothing$ contains a vertex, and that
\[
 \HH_i(Y_\tau;\Z)=0\qquad(\dim\tau=i,\ 0\le i<r).
\]
There is a family $(z_\sigma)_{\dim\sigma=r}$ generating the cycle
group $Z_r(K;\Z)$ with $z_\sigma$ supported in $Y_\sigma$.
\end{lemma}

\begin{proof}
Take $P_{-1}(1)$ to be a vertex of $Y_\varnothing$. For $0\le i<r$
construct $P_i:C_i(K)\to C_{i+1}(K)$ successively on the oriented
basis faces by requiring
\begin{equation}\label{eq:partial}
  P_i\tau\in C_{i+1}(Y_\tau),\qquad
  \partial P_i\tau=\tau-P_{i-1}\partial\tau .
\end{equation}
The right side is supported in $Y_\tau$ by nesting. For $i=0$ it is
a difference of vertices. For $i>0$ its boundary is
$\partial\tau-(1-P_{i-2}\partial)\partial\tau=0$.
In either case the homology hypothesis gives an integral filling.
Choose one for each basis face and extend linearly. For $\dim\sigma=r$ put
\[
             z_\sigma=\sigma-P_{r-1}\partial\sigma .
\]
By \eqref{eq:partial} this is a cycle in $Y_\sigma$. For any cycle
$z=\sum_\sigma m_\sigma\sigma$,
\[
          \sum_\sigma m_\sigma z_\sigma=z-P_{r-1}\partial z=z .
          \qedhere
\]
\end{proof}

For $r=1$ one can take $P_0u$ to be a path from the chosen base vertex
to $u$ in $Y_{\{u\}}$. Then $z_{[u,v]}=P_0u+[u,v]-P_0v$ is the chain of a closed
walk. Using the same path for every occurrence of $u$ makes the path
terms cancel in any cycle.

When we add a vertex $v$ to an induced subcomplex $K'$, the new
complex is $K'\cup(v*L)$, where $L\subseteq K'$ is the link of $v$
in the new complex. Every $r$-cycle $z$ in $L$ bounds, since
$\partial(v*z)=z$. The reduced Mayer--Vietoris sequence gives
\[
 H_r(K';\Z)\longrightarrow H_r(K'\cup(v*L);\Z)
              \longrightarrow\HH_{r-1}(L;\Z).
\]
Thus $\HH_{r-1}(L;\Z)=0$ ensures that the map on $H_r$ is surjective.
We will use the cone fillings to control its kernel.

\section{Quotients by random subsets of generators}\label{sec:group}
\begin{lemma}\label{lem:decay}
Let $g_1,\ldots,g_m$ generate a finitely generated abelian group $G$.
Take $h(G)=\rk G$ or, on finite abelian groups, $h(G)=\log|G|$.
For a random set $J\subseteq[m]$ let $N_J=\langle g_i:i\in J\rangle$.
If $\PP(i\in J)\ge q$ for every $i$, with $0\le q\le1$, then
\begin{equation}\label{eq:decay}
              \E h(G/N_J)\le (1-q)h(G).
\end{equation}
\end{lemma}

\begin{proof}
Put $G_0=0$, $G_i=\langle g_1,\ldots,g_i\rangle$ and
$d_i=h(G_i)-h(G_{i-1})$. Both functions $h$ are nonnegative and
additive on short exact sequences in their respective categories,
so $d_i=h(G_i/G_{i-1})\ge0$. For a fixed $J$, set
$M_i=\langle g_j:j<i,\ j\in J\rangle$. If $i\in J$, inclusion induces
a surjection
\[
    (M_i+\langle g_i\rangle)/M_i\twoheadrightarrow G_i/G_{i-1}.
\]
Adding $g_i$ to $M_i$ therefore increases $h$ by at least $d_i$.
Summing over $J$ and taking expectations gives
$\E h(N_J)\ge\sum_i d_i\PP(i\in J)\ge qh(G)$.
Subtracting from $h(G)$ proves \eqref{eq:decay}.
\end{proof}

Only the marginal probabilities enter this estimate. It also holds
for any further quotient of $G/N_J$. A quotient of $\Z$ can have
arbitrarily large finite order, so at the end of the rank estimate we
will bound the order directly from the boundary matrix.

\begin{lemma}\label{lem:size}
If $K$ has at most $n$ vertices and $G=H_r(K;\Z)$ is finite, then
\begin{equation}\label{eq:size}
      \log |G|\le \tfrac12\binom n{r+1}\log(r+2).
\end{equation}
\end{lemma}

\begin{proof}
Let $M$ be the matrix of $\partial_{r+1}$ and let $s=\rk M$.
The finite group $G$ embeds in the torsion subgroup of $C_r(K)/\im M$.
By Smith normal form the order of this subgroup is the greatest common
divisor of the absolute values of the nonzero $s\times s$ minors of $M$,
with value one if $s=0$. Each column of $M$ has $r+2$ entries equal to
$\pm1$ and all other entries zero. Hadamard's inequality bounds each
such minor in absolute value by $(r+2)^{s/2}$, and
$s\le\binom n{r+1}$.
\end{proof}

\section{Induction on dimension and the law of the links}\label{sec:links}
We prove Theorem~\ref{thm:vanish} by induction on $r$. For $r=0$ a
disconnected graph has a nonempty set of $s\le n/2$ vertices with no
edge to its complement. The probability of disconnection is at most
\[
 \sum_{1\le s\le n/2}\binom ns (1-p_1)^{s(n-s)}
 \le\sum_{1\le s\le n/2}(ne^{-np_1/2})^s .
\]
If the ratio is at most $1/2$, the sum is at most $2ne^{-np_1/2}$.
Otherwise $2ne^{-np_1/2}>1$, so the probability bound holds in both
cases. Here $\lambda_0=np_1$.

Suppose $r\ge1$ and \eqref{eq:vanish} holds in all lower degrees.
We may assume $n\ge12$ and $\lambda\ge16$ by increasing $A_r$, since
$\lambda\le n$. Partition $[n]$ into three sets $A,B,C$ whose sizes
differ by at most one. Each has at least $n/4$ vertices. Start with
$K=X[A]$, and list first the vertices of $B$ and then those of $C$ in
a fixed order $v_1,\ldots,v_M$, where $M=|B|+|C|$. Put
\[
 X_0=K,\qquad X_j=X[A\cup\{v_1,\ldots,v_j\}],\qquad
 L_j=\lk_{X_j}(v_j).
\]
Let
$\cL=\bigcap_{j=1}^M\{\HH_{r-1}(L_j;\Z)=0\}$.

Fix $j$ and write $v=v_j$. The vertices of $L_j$ are selected from
the preceding vertices by the independent trials $\xi_{\{u,v\}}$.
Their number $m$ has mean at least $np_1/4$, so a Chernoff bound gives
\[
 \PP\{m<np_1/8\}\le e^{-np_1/32}\le e^{-\lambda/32}.
\]
Conditional on this vertex set, the lower model for $L_j$ uses the
variables $\xi_S\xi_{S\cup\{v\}}$ for $|S|=i+1\ge2$. They involve
disjoint pairs of trials for distinct $S$ and have success probabilities
at least $p_i p_{i+1}$. Pascal's identity gives
\begin{equation}\label{eq:pascal}
          p_1\prod_{i=1}^{r}(p_i p_{i+1})^{\binom ri}=\rho_r .
\end{equation}
On $m\ge np_1/8$ the parameter for degree $r-1$ in $L_j$ is at least
$\lambda/8$. Applying the induction hypothesis, averaging over the
vertex set and summing over $j$ yields
$\PP(\cL^c)\le C_1n^{C_2}e^{-c\lambda}$. This calculation uses the
unconditional law of each link. In particular the faces of $K$ are
still random when we compute this law.

\section{Two rounds of exposure for each vertex}\label{sec:expose}
For each $j$ and each nonempty $S\subseteq A$,
replace $\xi_{S\cup\{v_j\}}$ by $W_{j,S}\vee V_{j,S}$. Take all
these new trials to be independent of one another and of the unreplaced
trials, with both success probabilities equal to
\[
        1-\sqrt{1-a_{S\cup\{v_j\}}}\ \ge\ p_{|S|}/2 .
\]
The probability that both trials fail is $1-a_{S\cup\{v_j\}}$,
so this construction preserves the law of $X$.

For $\tau\subseteq A$, $|\tau|\le r+1$, define a subcomplex of $K$ by
\[
 Y_{j,\tau}=\{\eta\in K:\ 
 W_{j,S}=1\text{ whenever }\varnothing\ne S\subseteq\eta,\
 S\nsubseteq\tau\}.
\]
Thus we waive precisely the $W$-requirements internal to $\tau$.
These complexes are nested in $\tau$, and $\tau\in Y_{j,\tau}$ whenever
$\tau\in K$. In the flag model this construction takes the form
\[
 Y_{j,\tau}=K[W_j\cup\tau],\qquad
 W_j=\{u\in A:W_{j,\{u\}}=1\}.
\]
All faces use the same random set $W_j$, with the vertices of $\tau$
added for the filling associated to $\tau$.

Fix a deterministic $\tau\subseteq A$ of size at most $r$, allowing
$\tau=\varnothing$. We estimate the homology of $Y_{j,\tau}$ whether
or not $\tau$ is a face. Its vertices are the vertices in $\tau$
together with those outside $\tau$ selected by the singleton
$W$-trials in $A$. Their number $m$ has mean at least $np_1/8$, and
\[
                \PP\{m<np_1/16\}\le e^{-np_1/64}.
\]
Given the vertex set, the trials for $|S|=i+1\ge2$ are $\xi_S$ if
$S\subseteq\tau$ and $\xi_SW_{j,S}$ otherwise. These trials are
independent with success probabilities at least $q_i=p_i p_{i+1}/2$.
For $0\le t<r$ and $m\ge np_1/16$, we obtain
\[
 m\prod_{i=1}^{t+1}q_i^{\binom{t+1}i}
 \ge m\prod_{i=1}^r q_i^{\binom ri}
 \ge \frac{\lambda}{16\cdot 2^{2^r-1}} .
\]
The first inequality follows by comparing exponents, since $q_i\le1$, and the second uses
\eqref{eq:pascal} and $\sum_{i=1}^r\binom ri=2^r-1$.

Let $\cG$ be the event that every $Y_{j,\varnothing}$ has a vertex
and that for every $j$ and $1\le|\tau|\le r$,
$\HH_{|\tau|-1}(Y_{j,\tau};\Z)=0$. Since $np_1/16\ge1$, the size
estimate handles the empty face. For the other sets apply the induction
hypothesis in degree $|\tau|-1$. A union bound over $O_r(n^{r+1})$
pairs $(j,\tau)$ gives $\PP(\cG^c)\le C_1n^{C_2}e^{-c\lambda}$.

On $\cG$, apply Lemma~\ref{lem:cycles} to $K$ with the family
$(Y_{j,\tau})_{\tau\in K,\,\dim\tau\le r}$ for each $j$.
The resulting cycles $z_{j,\sigma}$ can be chosen using only $K$ and
the $W$-trials. For instance, minimize the sum of the absolute values
of the coefficients of each filling, breaking ties lexicographically
in a fixed ordering of the oriented faces.

In the second round let $J_j$ consist of the $r$-faces $\sigma$ of $K$
for which $V_{j,S}=1$ for every nonempty $S\subseteq\sigma$.
For $\sigma\in J_j$ the $V$-trials supply all the requirements waived
in $Y_{j,\sigma}$. Thus $Y_{j,\sigma}\subseteq L_j$, and
$z_{j,\sigma}$ bounds its cone with apex $v_j$ in $X_j$. Conditional
on $K$ and all the $W$-trials, each $r$-face of $K$ belongs to $J_j$
with probability at least
\begin{equation}\label{eq:q}
 q=\prod_{i=1}^{r+1}(p_i/2)^{\binom{r+1}i}
   =2^{-(2^{r+1}-1)}\lambda/n .
\end{equation}

\section{The rank and the order of the homology group}\label{sec:groups}
\begin{proof}[Completion of the proof of Theorem~\ref{thm:vanish}]
Put $b_0=|B|$ and $G_j=H_r(X_j;\Z)$. Let $\cF_0$ be generated by all
the $W$-trials and all the original $\xi$-trials that were not
replaced. Let $\cF_j$ also reveal $V_{i,S}$ for $i\le j$. The event
$\cG$ and the choices of cycles on it are $\cF_0$-measurable, and
$X_j,L_j,J_j$ are $\cF_j$-measurable. Since the $V_{j,S}$ are
independent of $\cF_{j-1}$, the lower bound \eqref{eq:q} holds
conditional on $\cF_{j-1}$.

Define the decreasing events
\[
  \cA_j=\cG\cap\bigcap_{i=1}^j\{\HH_{r-1}(L_i;\Z)=0\},
  \qquad 0\le j\le M .
\]
On $\cA_{j-1}$ the map $G_0\to G_{j-1}$ is surjective by
Section~\ref{sec:cycles}. The images of the classes $[z_{j,\sigma}]$
therefore generate $G_{j-1}$. Let $N_j$ be the subgroup generated by
the images indexed by $J_j$. The cone fillings show that
$N_j\subseteq\ker(G_{j-1}\to G_j)$. On $\cA_j$ this map is also
surjective, so $G_j$ is a quotient of $G_{j-1}/N_j$.

Fix an atom of $\cF_{j-1}$ of positive probability in $\cA_{j-1}$.
Lemma~\ref{lem:decay} gives
\[
  \E\bigl[h(G_{j-1}/N_j)\mid\cF_{j-1}\bigr]
           \le (1-q)h(G_{j-1}),
\]
where we use log order only when $G_{j-1}$ is finite. The expectation
averages over all outcomes of the $j$th round, including those for
which $\HH_{r-1}(L_j;\Z)\ne0$. On these latter outcomes we set the
quantity being estimated to zero. In this way we use surjectivity
only where it holds and retain the marginal bound for $J_j$.

For $0\le j\le b_0$, put $R_j=\ind_{\cA_j}\rk G_j$. On
$\cA_{j-1}$ we have $R_j\le\rk(G_{j-1}/N_j)$, and off
$\cA_{j-1}$ both $R_j$ and $R_{j-1}$ vanish. Thus
\[
       \E(R_j\mid\cF_{j-1})\le(1-q)R_{j-1}
       \qquad(1\le j\le b_0).
\]
As $R_0\le\binom n{r+1}$, iteration and Markov's inequality give
\[
 \PP\{\cA_{b_0},\ \rk G_{b_0}>0\}
       \le \E R_{b_0}\le n^{r+1}e^{-qb_0}.
\]

For $b_0\le j\le M$ define
\[
 T_j=
 \begin{cases}
  \log |G_j| & \text{on }\cA_j\cap\{\rk G_{b_0}=0\},\\
  0 & \text{otherwise}.
 \end{cases}
\]
In the first case $G_j$ is a quotient of the finitely generated group
$G_{b_0}$ of rank zero and is therefore finite. For $j>b_0$ apply the
conditional estimate for log order on
$\cA_{j-1}\cap\{\rk G_{b_0}=0\}$. Off this event both variables vanish,
so
\[
          \E(T_j\mid\cF_{j-1})\le(1-q)T_{j-1}.
\]
By \eqref{eq:size} and the fact that $T_M>0$ implies $T_M\ge\log 2$,
\[
    \PP\{T_M>0\}\le
     \frac{\binom n{r+1}\log(r+2)}{2\log 2} e^{-q|C|}.
\]
If $G_M\ne0$, then at least one of $\cG^c$, $\cL^c$,
$\cA_{b_0}\cap\{\rk G_{b_0}>0\}$ and $\{T_M>0\}$ occurs.
Since $q\min\{|B|,|C|\}\ge 2^{-(2^{r+1}+1)}\lambda$,
the four bounds prove \eqref{eq:vanish}.
\end{proof}

\section{Higher connectivity}\label{sec:conn}
A space is $r$-connected if it is path connected and its homotopy
groups $\pi_i$ vanish for $1\le i\le r$.

\begin{corollary}\label{cor:conn}
For every fixed integer $r\ge2$, the complex of Section~\ref{sec:model} satisfies
\[
  \PP\{X\text{ is not }r\text{-connected}\}
        \le An^B e^{-c\lambda_r}
\]
for positive constants $A,B,c$ depending only on $r$.
\end{corollary}

\begin{proof}
We first prove simple connectivity using intersections of vertex links,
as in Costa and Farber \cite[\S7 of the preprint]{CF}. We may assume
$n\ge6$ and $\lambda_r\ge16$. Since $r\ge2$,
\[
 \lambda_r\le np_1^3p_2^2\le\min\{np_1^3,np_1^2p_2\}.
\]
For a given triple of vertices the probability of having no common
neighbor is at most $(1-p_1^3)^{n-3}$. Conditional on the presence of
a given edge, the probability that it lies in no $2$-face is at most
$(1-p_1^2p_2)^{n-2}$. Summing over triples and pairs gives a bound of
the asserted form for the probability of either failure.

For distinct vertices $x,y$ let $U$ be their set of common neighbors.
Consider the $1$-skeleton of $\lk_X(x)\cap\lk_X(y)$ on $U$. An edge
$uv$ belongs to this graph precisely when both $xuv$ and $yuv$ are
$2$-faces. The mean of $|U|$ is at least $(n-2)p_1^2$, so
\[
         \PP\{|U|<np_1^2/4\}\le e^{-np_1^2/24}.
\]
Conditional on $U$, the remaining trials for an edge $uv$ are $\xi_{uv}$,
$\xi_{xuv}$ and $\xi_{yuv}$, where subscripts denote vertex sets.
They give independent edges of probabilities at least $p_1p_2^2$.
For $|U|\ge np_1^2/4$ the graph is nonempty and the degree-zero
bound of Section~\ref{sec:links} gives a conditional probability of
disconnection at most
\[
        2n\exp(-|U|p_1p_2^2/2)\le 2n e^{-\lambda_r/8}.
\]
A union bound over all pairs suffices.

Assume now that all these conditions hold. In particular $X$ is
path connected. Across the two triangles at an auxiliary edge $uv$,
the paths $xuy$ and $xvy$ are homotopic relative to their endpoints.
Connectivity of the intersection graph gives the same conclusion for
any two paths of length two between $x$ and $y$. If $xy$ is an edge
of $X$, a triangle containing it gives a homotopy from $xy$ to one
such path.

Map each edge of the complete graph on $[n]$ to a chosen two-edge
path with the same endpoints, reversing the path for the reverse
orientation. For each triple, we can replace its three paths by paths
through a single common neighbor. Their concatenation contracts by
backtracking. The map thus extends over the $2$-skeleton of the simplex
on $[n]$, which is simply connected. Every edge loop in $X$ is
homotopic to the image of the corresponding loop in the complete
graph. This proves $\pi_1(X)=0$.

Finally $\lambda_i\ge\lambda_r$ for $0\le i\le r$, by comparison of
the exponents in the products defining $\rho_i$. Theorem~\ref{thm:vanish}
and a union bound give simultaneous vanishing of the reduced integral
homology in these degrees outside an event of probability at most
$An^B e^{-c\lambda_r}$. Starting with simple connectivity, apply the
Hurewicz theorem successively in degrees $2,\ldots,r$.
\end{proof}

In particular, $X(n,n^{-\alpha})$ is $r$-connected \whp{} for every
fixed $r\ge2$ and $0\le\alpha<1/(r+1)$, as conjectured by Kahle
\cite[\S9]{K09}. Indeed, $np^{r+1}$ then grows as a positive power of
$n$. Mehta \cite[Theorem~1.6]{Mehta} proved $r$-connectivity \whp{}
for $p\ge n^{-2/(4r-1)+\eps}$ with fixed $\eps>0$.

\section{Vanishing over all fields in high degrees}\label{sec:upper}
Write $d=k+1$. For $p\le n^{-1/d-\eps}$, Malen's collapsibility
theorem \cite[Theorem~1.1 of the preprint]{Malen} implies vanishing
of homology in degrees at least $d$. For the random graph process we
need a single event that also controls all earlier graphs and all
vertex deletions. We use the minimal support argument of
Kahle \cite[\S5]{K09} and the face adjacency argument in \cite{Malen}.

\begin{proposition}\label{prop:high}
Fix an integer $d\ge2$ and $\eps>0$. If $p\le n^{-1/d-\eps}$, then
with high probability every subgraph $H$ of $G(n,p)$ has clique
complex $X(H)$ satisfying
\[
     \HH_t(X(H);F)=0\qquad\text{for all }t\ge d
                                      \text{ and every field }F .
\]
\end{proposition}

\begin{proof}
Suppose a finite flag complex $X$ has $\HH_t(X;F)\ne0$ for some
$t\ge1$. Among cycles representing nonzero classes, choose $z$ with
the fewest vertices in its support, and write $S$ for this vertex set.
We may assume that the $t$-faces in the support are connected under
adjacency along $(t-1)$-faces. Indeed, the chains from distinct
components have boundaries with disjoint supports. Each component
therefore gives a cycle, and at least one represents a nonzero class.
Minimality ensures that its vertex set is still $S$.

For $v\in S$, write $z=v*z_v+z'$ with $v$ absent from $z'$, orienting
the cones with $v$ first. From $\partial z=0$ in the augmented complex
it follows that $z_v$ is a reduced $(t-1)$-cycle in
$\lk_{X[S]}(v)$. If $z_v=\partial w$ in this link, then
$z+\partial(v*w)=z'+w$ would be a homologous cycle on
$S\setminus\{v\}$, contradicting minimality.

It follows inductively that a flag complex with nonzero reduced
$t$-homology has at least $2t+2$ vertices. In degree zero two vertices
are necessary. For $t\ge1$, the link just considered is flag, so by
induction $v$ has at least $2t$ neighbors in $S$. It also has a
nonneighbor in $S\setminus\{v\}$, since otherwise $X[S]$ would be a
cone with apex $v$. This proves the induction and shows that $S$
spans at least $t|S|$ edges.

Choose an integer $L>d+1$ large enough that
\[
 L-(1/d+\eps)\bigl(dL-\tbinom{d+1}2\bigr)<0 .
\]
If $t\ge d$ and $|S|<L$, we have found $s=|S|$ vertices spanning at
least $ds$ edges. If $|S|\ge L$, take a rooted spanning tree of the
adjacency graph of the supporting $t$-faces. Visit parents before
children, listing vertices when they first appear. The first $d$
vertices form a clique. Every later vertex in the root face has at
least $d$ earlier neighbors, and a new vertex of any other face has
the $t$ vertices shared with its parent as earlier neighbors. Thus the
first $L$ vertices span at least
\[
           \binom d2+d(L-d)=dL-\binom{d+1}2
\]
edges, even if all $L$ occur in the root face.

In $G(n,p)$ the probability of either configuration is bounded by
\[
  2^{\binom L2}\left(\sum_{s=1}^{L-1} n^s p^{ds}
        + n^L p^{dL-\binom{d+1}2}\right)=o(1).
\]
Indeed, $np^d\le n^{-d\eps}$ and the last term tends to zero by the
choice of $L$. Absence of both configurations is inherited by every
subgraph and excludes such a cycle in every degree $t\ge d$ over
every field.
\end{proof}

\section{The bouquet and its number of spheres}\label{sec:bouquet}
\begin{proof}[Proof of Theorem~\ref{thm:bouquet}]
Set $r=k-1\ge2$. Choose $D_k$ so large that $cD_k>B+1$ in
Corollary~\ref{cor:conn}. Since $np^k\ge D_k\log n$, the complex
$X=X(n,p)$ is $(k-1)$-connected \whp{} By Proposition~\ref{prop:high} we
may also assume $H_t(X;F)=0$ for all $t>k$ and all fields $F$.

All integral homology groups of $X$ are finitely generated.
Taking $F=\Q$ gives rank zero above degree $k$. For each prime
$\ell$ and each $j\ge k$, the universal coefficient theorem gives a
surjection
\[
 H_{j+1}(X;\F_\ell)\twoheadrightarrow
 \Tor_1^\Z(H_j(X;\Z),\F_\ell)
 \cong \{x\in H_j(X;\Z):\ell x=0\}.
\]
The source vanishes simultaneously for all $\ell$. Thus $H_j(X;\Z)$
is torsion-free for every $j\ge k$. The only possibly nonzero reduced
integral homology group is $H_k(X;\Z)\cong\Z^b$.

Use the Hurewicz isomorphism $\pi_k(X)\to H_k(X;\Z)$ to represent a
basis by based maps of $k$-spheres. The induced map
\[
                \bigvee_{\ell=1}^{b} S^k\longrightarrow X
\]
is an integral homology isomorphism between simply connected CW
complexes. The homology form of Whitehead's theorem makes it a
homotopy equivalence. We regard the empty wedge as a point.

Let $f_j$ count the $j$-faces of $X$ and put
$\mu=\E f_k=\binom n{k+1}p^{\binom{k+1}2}$. Taking ranks in the
simplicial chain complex gives
\[
                  f_k-f_{k-1}-f_{k+1}\le b\le f_k .
\]
Since $\E f_j=\binom n{j+1}p^{\binom{j+1}2}$, we have
\[
 \frac{\E(f_{k-1}+f_{k+1})}{\mu}
 =\frac{k+1}{(n-k)p^k}+\frac{n-k-1}{k+2}p^{k+1}=o(1).
\]
Two candidate $(k+1)$-cliques meeting in at most one vertex have
independent indicators. If they share $s$ vertices they have
$\binom s2$ edge trials in common, and there are
$O_k(n^{2k+2-s})$ such ordered pairs, including the diagonal for
$s=k+1$. Consequently
\[
 \frac{\Var f_k}{\mu^2}
 \le C_k\sum_{s=2}^{k+1}n^{-s}p^{-\binom s2}
 \le C_k\sum_{s=2}^{k+1}n^{-s/2}=o(1),
\]
where the second inequality uses $p\ge n^{-1/k}$ and $s-1\le k$.
Chebyshev's inequality for $f_k$ and Markov's inequality for
$f_{k-1}+f_{k+1}$ give $b/\mu\to1$ in probability.
\end{proof}

Both conclusions of Theorem~\ref{thm:bouquet} hold under the assumptions
\[
            np^k\ge D_k\log n,\qquad p=o(n^{-1/(k+1)}).
\]
Indeed, Newman \cite[Remark~2.2]{Newman}, with $d=k+1$, shows that
$X(n,p)$ collapses to a complex of dimension at most $k$ \whp{}
This gives the simultaneous vanishing above degree $k$ used in the
proof, and $np^{k+1}=o(1)$ still gives $\E f_{k+1}=o(\mu)$.

\section{The random graph process and vertex deletions}\label{sec:process}
Give each potential edge $e$ an independent uniform birth time $U_e$
in $[0,1]$. Let $G_t$ be the graph on $[n]$ with edges $e$ such
that $U_e\le t$, and write
$X_t$ for its flag complex. For each deterministic $t$, the law of
$X_t$ is that of $X(n,t)$.

\begin{corollary}\label{cor:process}
For every fixed integer $k\ge3$ there are constants $D,\eta>0$
depending only on $k$ with the following property. Fix $\eps>0$
and let $t_0=t_0(n)$ and $t_1=t_1(n)$ be deterministic times with
\[
 0\le t_0\le t_1\le n^{-1/(k+1)-\eps},\qquad
 \Lambda=nt_0^k\ge D\log n .
\]
Put $s=\lfloor\eta\Lambda/\log n\rfloor$. With high probability,
simultaneously for all $t\in[t_0,t_1]$ and all $S\subseteq[n]$ with
$|S|\le s$, the induced complex $X_t\bigl[[n]\setminus S\bigr]$ is
homotopy equivalent to a finite bouquet of $k$-spheres. The number of
spheres may depend on $t$ and $S$ and may be zero.
\end{corollary}

\begin{proof}
Apply Proposition~\ref{prop:high} to $G_{t_1}$ with $d=k+1$.
Every graph obtained at an earlier time by deleting vertices is a
subgraph of $G_{t_1}$. Hence the probability that high-dimensional
vanishing fails anywhere in the stated family is $o(1)$.

For $(k-1)$-connectivity it suffices to check $t_0$ and the edge
birth times in the interval, since the process is constant between
successive births. Fix $S$ with $|S|\le s$. Since
$s\le\eta n/\log n=o(n)$, there are $m=n-|S|\ge n/2$ remaining
vertices for large $n$. Conditional on $U_e=u\in[t_0,t_1]$, every
remaining edge other than $e$ is present at time $u$ independently
with probability $u$. If both endpoints of $e$ remain, that edge
is present with probability one. Corollary~\ref{cor:conn} applies
to this inhomogeneous model and bounds the conditional probability
of failure by
\[
               An^B e^{-cmu^k}\le An^B e^{-c\Lambda/2}.
\]
Integration over $u\in[t_0,t_1]$ gives the same upper bound for the
joint event that $U_e$ lies in the interval and connectivity fails at
$U_e$ after deleting $S$. The bound holds at $t_0$ as well.

There are at most $(s+1)n^s$ choices for $S$, with
$n^s\le\exp(\eta\Lambda)$. A union bound shows that the probability
of any failure of $(k-1)$-connectivity is at most
\[
 (1+\tbinom n2)(s+1)n^s An^B e^{-c\Lambda/2}
 \le 2A n^{B+3}\exp\{-(c/2-\eta)\Lambda\}.
\]
Choose $0<\eta<c/4$ and $D>4(B+4)/c$. This bound tends to zero.
Together with the $o(1)$ bound at $t_1$, this gives the two hypotheses
of the deterministic argument in Section~\ref{sec:bouquet} for every
$t$ and $S$ under consideration.
\end{proof}

\section{Isolated faces at the logarithmic scale}\label{sec:lower}
Kahle's rational cohomology bound \cite[Theorem~1.1, part~(2)]{K14}
already implies positive rank in the following range. The construction in Lemma~\ref{lem:cycles} gives an explicit
integral class and a homomorphism detecting it.

\begin{proposition}\label{prop:lower}
Fix an integer $r\ge1$ and a constant $0<a<1+r/2$.
If $np^{r+1}=a\log n$, then with high probability
$H_r(X(n,p);\Z)$ has a direct summand isomorphic to $\Z$.
\end{proposition}

\begin{proof}
Put $h=r+1$. Call an $r$-face isolated if it is contained in no
$(r+1)$-face, and let $Z$ count these maximal $r$-faces. An $h$-set
must span a clique and have no common neighbor outside it, so
\[
 \E Z=\binom nh p^{\binom h2}(1-p^h)^{n-h}
      =n^{1+r/2-a+o(1)}\longrightarrow\infty .
\]
For two distinct $h$-sets meeting in $j$ vertices, $0\le j<h$, require
both cliques and exclude common neighbors of either set outside their
union. Ignoring the remaining restrictions inside the union bounds the
joint probability of isolation from above by
\[
        p^{2\binom h2-\binom j2}
         (1-2p^h+p^{2h-j})^{n-2h+j}.
\]
To compare the last factor with the product of the two individual
probabilities, put $x=p^h$ and $y=p^{2h-j}$. Expanding
$\log(1+u)=u+O(u^2)$ gives
\[
 \log\frac{(1-2x+y)^{n-2h+j}}{(1-x)^{2(n-h)}}
 =O_h(x+ny+nx^2)=o(1),
\]
uniformly in $j<h$, since $y\le p^{h+1}$ and
$np^{h+1}=ap\log n=o(1)$. There are
$\binom nh\binom hj\binom{n-h}{h-j}$ ordered pairs at overlap $j$.
Separating the diagonal and the disjoint pairs gives
\[
 \frac{\E Z^2}{(\E Z)^2}
 \le \frac1{\E Z}+1+o(1)+
 O_h\left(\sum_{j=1}^{h-1}n^{-j}p^{-\binom j2}\right)=1+o(1).
\]
Indeed, $p\ge n^{-1/h}$ for large $n$, and each summand is at most
$n^{-j/2}$. The second moment bound gives $Z>0$ \whp{}

Also $np^r/\log n=a/p\to\infty$. Apply Theorem~\ref{thm:vanish}
in degrees $0\le i<r$ to each induced subcomplex obtained by deleting
at most $h$ vertices. Each parameter is at least $(n-h)p^r$, and
there are $O_h(n^h)$ deletion sets. Hence with high probability all
these reduced integral homology groups vanish simultaneously.

On the intersection of the two events choose an isolated face
$\sigma$ of $X=X(n,p)$. Put $W=[n]\setminus\sigma$ and set
$Y_\tau=X[W\cup\tau]$ for every face $\tau$ of dimension at most $r$,
including the empty face. These subcomplexes satisfy the hypotheses of
Lemma~\ref{lem:cycles}, since each omits at most $h$ vertices and
$W$ is nonempty for large $n$. In the cycle
$z_\sigma=\sigma-P_{r-1}\partial\sigma$ constructed there, the
coefficient of $\sigma$ is one. Indeed, the filling of each facet
$\tau$ of $\sigma$ lies in $Y_\tau$, which omits the vertex of
$\sigma\setminus\tau$. Since $\sigma$ is isolated, its coefficient
vanishes on all $r$-boundaries. Taking this coefficient induces a
homomorphism $H_r(X;\Z)\to\Z$ with section $1\mapsto[z_\sigma]$.
\end{proof}

For $r=k-1$, a free summand in $H_{k-1}$ precludes a bouquet of
$k$-spheres. Thus for each fixed $0<a<(k+1)/2$ the bouquet conclusion
fails \whp{} at $np^k=a\log n$. Together with
Theorem~\ref{thm:bouquet} this gives the order $(\log n/n)^{1/k}$
of the lower endpoint. The bounds leave the sharp constant for
vanishing of integral homology undetermined.

\section*{AI disclosure}
GPT-6.3 Astra provided the proof presented in this paper. The authors
revised and formalized the proof.


\newpage
\begin{thebibliography}{9}
\bibitem{K14}
M. Kahle, \href{https://doi.org/10.4007/annals.2014.179.3.5}{\emph{Sharp vanishing thresholds for cohomology of random flag complexes}},
Ann. of Math. (2) \textbf{179} (2014), no.~3, 1085--1107.

\bibitem{K09}
M. Kahle, \href{https://doi.org/10.1016/j.disc.2008.02.037}{\emph{Topology of random clique complexes}},
Discrete Math. \textbf{309} (2009), no.~6, 1658--1671.

\bibitem{Survey}
M. Kahle, \href{https://www.csun.edu/~ctoth/Handbook/chap22.pdf}{\emph{Random simplicial complexes}},
in \emph{Handbook of Discrete and Computational Geometry}, 3rd ed.,
J.~E. Goodman, J. O'Rourke, and C.~D. T\'oth (eds.), Chap.~22,
preliminary version of August 6, 2017, 581--603.

\bibitem{Malen}
G. Malen, \href{https://doi.org/10.1016/j.disc.2022.113267}{\emph{Collapsibility of random clique complexes}},
Discrete Math. \textbf{346} (2023), no.~3, Paper No.~113267.
\href{https://arxiv.org/abs/1903.05055}{arXiv:1903.05055}.

\bibitem{Newman}
A. Newman, \href{https://doi.org/10.1112/jlms.12872}{\emph{One-sided sharp thresholds for homology of random flag complexes}},
J. Lond. Math. Soc. (2) \textbf{109} (2024), no.~3, Paper No.~e12872.

\bibitem{CF}
A. Costa and M. Farber, \href{https://doi.org/10.1142/S179352531650014X}{\emph{Large random simplicial complexes, I}},
J. Topol. Anal. \textbf{8} (2016), no.~3, 399--429.
\href{https://arxiv.org/abs/1503.06285}{arXiv:1503.06285}.

\bibitem{Mehta}
M. Mehta, \emph{Integer homology of random flag complexes and bouquets of
$3$-spheres}, preprint, December 30, 2026,
\href{https://arxiv.org/abs/2612.49161v1}{arXiv:2612.49161v1}.
\end{thebibliography}
\end{document}